\documentclass[11pt]{article}
\usepackage[letterpaper,left=1.03in,right=1.03in,top=1.04in,bottom=1.02in,headheight=14pt,headsep=16pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype,booktabs,graphicx,xcolor,fancyhdr}
\usepackage{tikz}
\usepackage{listings}
\definecolor{ink}{HTML}{132E43}
\definecolor{pine}{HTML}{006962}
\definecolor{rust}{HTML}{A6401C}
\usepackage[unicode,colorlinks,linkcolor=pine,urlcolor=pine,citecolor=pine]{hyperref}
\hypersetup{pdftitle={A cubic counterexample to Sidorenko's inequality},pdfauthor={Jack Koch}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\providecommand{\tightlist}{\setlength{\itemsep}{1pt}\setlength{\parskip}{1pt}}
\newsavebox{\fitbox}
\newcommand{\fit}[1]{\sbox{\fitbox}{#1}\ifdim\wd\fitbox>\linewidth
\typeout{FITTING \the\wd\fitbox\space to \the\linewidth\space at \the\inputlineno}
\resizebox{\linewidth}{!}{\usebox{\fitbox}}\else\usebox{\fitbox}\fi}
\makeatletter
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}{-12pt plus -2pt minus -2pt}{3pt}{\normalfont\large\bfseries\color{pine}}}
\renewcommand\subsubsection{\@startsection{subsubsection}{3}{\z@}{-8pt plus -1pt minus -1pt}{2pt}{\normalfont\normalsize\bfseries}}
\makeatother
\begin{document}
\color{ink}\thispagestyle{plain}
\setlength{\abovedisplayskip}{5pt plus 1pt minus 1pt}
\setlength{\belowdisplayskip}{5pt plus 1pt minus 1pt}
\setlength{\abovedisplayshortskip}{4pt plus 1pt}
\setlength{\belowdisplayshortskip}{4pt plus 1pt}
\noindent{\sffamily\small\bfseries\color{pine}COMBINATORICS\hfill 26 DECEMBER 2026}\par
{\color{pine}\rule{\linewidth}{0.85pt}}\par\vspace{6pt}
{\fontsize{23}{26}\selectfont\bfseries A cubic counterexample to\\Sidorenko's inequality\par}
\vspace{5pt}{\large Jack Koch}\par\vspace{5pt}
\begingroup\small\textbf{Abstract.} We prove the existence of a connected simple 3-regular bipartite graph of girth six that violates Sidorenko's inequality. Degree three is the smallest possible regular degree. We first construct a positive Markov kernel on which a subdivided pentagonal prism has a strict density deficit. A parity restriction on matrix coordinates makes it possible to retain the deficit while obtaining strict $L^{3/2}\to L^3$ contraction. Random matchings complete copies of the prism to a cubic graph. A finite rank enumeration is checked by computer.\par\endgroup\vspace{6pt}
\textbf{Theorem.} There exist finite simple graphs \(R,G\), with \(R\) connected, bipartite and 3-regular of girth six, such that \[t(R,G)<t(K_2,G)^{|E(R)|}.\] We use the \href{https://arxiv.org/pdf/1004.4236\#page=2}{finite formulation of Conlon, Fox and Sudakov, Conjecture 1}. Here \(t(F,G)=\mathrm{hom}(F,G)/|V(G)|^{|V(F)|}\), so all vertices are sampled independently with replacement. The order of the cubic graph is unspecified. Degree three is the first possible regular degree for such a violation. A finite bipartite graph regular of degree two is a disjoint union of even cycles, each satisfying the inequality by the even trace bound and the constant-vector test. A matching gives equality.

We start with a subcubic seed. Its shortest cycles are the seven faces of a plane graph. To enforce a negative sign on their joint contribution we assign one independent matrix coordinate to each set of \textbf{one, two or three} faces, including sets of nonadjacent faces. A second layer of independent vertex signs ensures that the odd edges for each color form an even subgraph. This allows us to count only restricted Fourier terms. The resulting estimates on proper subsets of the edges will be uniform in the assigned colors.

\begin{center}
\begin{minipage}{.47\linewidth}\centering
\begin{tikzpicture}[every node/.style={inner sep=0pt,minimum size=4.7mm,font=\sffamily\bfseries\footnotesize,text=white}]
\node[circle,fill=pine] (v2) at (0.000000,1.320000) {2};
\node[circle,fill=ink] (v3) at (1.255395,0.407902) {3};
\node[circle,fill=pine] (v1) at (0.775877,-1.067902) {1};
\node[circle,fill=ink] (v6) at (-0.775877,-1.067902) {6};
\node[circle,fill=pine] (v5) at (-1.255395,0.407902) {5};
\node[circle,fill=pine] (v9) at (0.000000,2.980000) {9};
\node[circle,fill=ink] (v4) at (2.834148,0.920871) {4};
\node[circle,fill=pine] (v0) at (1.751600,-2.410871) {0};
\node[circle,fill=ink] (v7) at (-1.751600,-2.410871) {7};
\node[circle,fill=ink] (v8) at (-2.834148,0.920871) {8};
\node[rectangle,rounded corners=1pt,fill=ink] (v12) at (1.263738,-1.739387) {12};
\node[rectangle,rounded corners=1pt,fill=pine] (v13) at (2.044772,0.664387) {13};
\node[rectangle,rounded corners=1pt,fill=ink] (v10) at (-0.627697,0.863951) {10};
\node[rectangle,rounded corners=1pt,fill=pine] (v14) at (-1.263738,-1.739387) {14};
\node[rectangle,rounded corners=1pt,fill=pine] (v15) at (-2.292874,-0.745000) {15};
\node[rectangle,rounded corners=1pt,fill=ink] (v11) at (0.000000,2.150000) {11};
\draw[ink!78,line width=.85pt] (v0) -- (v12);
\draw[ink!78,line width=.85pt] (v12) -- (v1);
\draw[ink!78,line width=.85pt] (v1) -- (v3);
\draw[ink!78,line width=.85pt] (v2) -- (v3);
\draw[ink!78,line width=.85pt] (v0) -- (v4);
\draw[ink!78,line width=.85pt] (v3) -- (v13);
\draw[ink!78,line width=.85pt] (v13) -- (v4);
\draw[ink!78,line width=.85pt] (v2) -- (v10);
\draw[ink!78,line width=.85pt] (v10) -- (v5);
\draw[ink!78,line width=.85pt] (v1) -- (v6);
\draw[ink!78,line width=.85pt] (v5) -- (v6);
\draw[ink!78,line width=.85pt] (v0) -- (v7);
\draw[ink!78,line width=.85pt] (v6) -- (v14);
\draw[ink!78,line width=.85pt] (v14) -- (v7);
\draw[rust,line width=2pt] (v5) -- (v8);
\draw[ink!78,line width=.85pt] (v7) -- (v15);
\draw[ink!78,line width=.85pt] (v15) -- (v8);
\draw[ink!78,line width=.85pt] (v2) -- (v11);
\draw[ink!78,line width=.85pt] (v11) -- (v9);
\draw[ink!78,line width=.85pt] (v4) -- (v9);
\draw[ink!78,line width=.85pt] (v8) -- (v9);
\end{tikzpicture}\end{minipage}\hfill
\begin{minipage}{.50\linewidth}\small
\textbf{Figure 1. The seed $H$.} The two colors of the vertices
indicate the bipartition. The six squares mark subdivision vertices,
which have degree two. The ten circles have degree three. Each of the
seven faces, including the outer face, has boundary length six.
\par\medskip
The thick edge $\{5,8\}$ carries the only negative sign in \S5.
Section 7 adds edges between copies and additional vertices until
every vertex has degree three.
\end{minipage}\end{center}
\clearpage\markboth{Cubic bipartite graphs}{}
The construction builds on \href{https://hexagonmath.org/pdf/2612.01621v1}{Li and Xu, \S{}\S{}4--7} and the \href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/preprints/A-counterexample-to-Sidorenkos-conjecture-September-23-2026/paper.pdf}{September 2026 Sidorenko counterexample}. Compare \href{https://doi.org/10.5281/zenodo.25264258}{Le\textquotesingle s prism} and \href{https://hexagonmath.org/2612.02907v1}{Mira\textquotesingle s incidence construction}. The final graph completion follows the idea of \href{https://github.com/tomato414941/truth-mines/pull/877}{the regular-completion proposal, PR 877}, discussed below. This paper gives the completion argument explicitly. The earlier proposal is conditional. Here we construct a single kernel satisfying both hypotheses at degree three.

\subsection{1. Pattern and conventions}

On a finite probability space with positive atom masses, write \(J=1\) for the constant kernel and \(t(A;W_e)\) for the expectation of the product of the indicated kernels on the edges of \(A\). All norms, sums defining convolution and inner products use probability measures unless specified otherwise.

Take the pentagonal bipyramid \(T\) with equator \(0,4,2,3,5\) and poles \(1,6\). The triangles in order from 0 to 9 are \[236,\quad123,\quad014,\quad124,\quad246,\quad015,\quad135,\quad356,\quad056,\quad046.\] Take its plane dual, and subdivide the edges dual to \(01,04,23,24,35,56\) once each, with new vertices 10 through 15 in that order. The resulting graph \(H\) has 21 steps (edges), ten vertices of degree three and six of degree two. Its bipartition has sides \[\{0,1,2,5,9,13,14,15\},\qquad\{3,4,6,7,8,10,11,12\}.\] The dual multigraph \(T'\) has the six listed edges doubled. Its seven vertices are called faces. A step has a type \(ij\), its two incident faces. Each face has perimeter six. The smallest cut of \(T'\) has size six and the smallest cut with both sides of size at least two has size eight. Thus \(H\) has girth six. The independence number of \(T\) is two, and deleting at most three vertices leaves \(T\) connected. These properties follow by inspection or the finite check below.

For a set of steps \(A\), call a face full if all six incident steps belong to \(A\). Let \(\delta C\) denote the set of steps with exactly one incident face in \(C\). Every even-degree subgraph of \(H\) is a cut \(\delta C\) in the dual, since those cuts are even and both spaces have dimension six over \(\mathbb F_2\). The two choices of \(C\) are complementary. More generally for any vector space of coefficients, all flows on oriented \(H\) are differences of adjacent face potentials with the usual orientation convention. The differences telescope and the dimensions agree. Inactive steps have zero difference. One potential can be fixed at zero.

\subsection{2. Distributions on symmetric matrices}

Let \(q\) tend to infinity through odd prime powers for which \(-1\) is a square, for instance \(5^a\). Write \(G=\operatorname{Sym}_3(\mathbb F_q)\) and let \(\chi\) be the quadratic character. For \(\xi=\pm1\) choose \(c_\xi\) with \(\chi(c_\xi)=\xi\). Let \(L_\xi\) be the probability density of \(c_\xi vv^t\) for \(v\) uniform in \(\mathbb F_q^3\), zero included. These densities are even. We use functions of a matrix as kernels by evaluating them at the difference of the two arguments. Set \[U=(L_++L_-)/2,\qquad V=(L_+-L_-)/2,\qquad E=U-J.\] Thus \(|V|\le U\) and \(|E|\le U+1\). For a matrix \(Y\) write \(r(Y)\) for rank and \(d(Y)\) for the determinant character of the nonsingular part \textbf{after congruence}, that is, of the form on the quotient by its radical. Set \(d(0)=1\). For a nontrivial additive character normalized to have quadratic Gauss sum \(\sqrt q\), with the trace pairing, one has \[\widehat L_\xi(Y)=\xi^{r(Y)}d(Y)q^{-r(Y)/2}.\] Indeed, diagonalize by congruence and multiply the one-variable sums. The Gauss sum is real by \(\chi(-1)=1\), has modulus \(\sqrt q\) by differencing squares, and scaling by a nonsquare changes its sign. Thus \(\widehat V\) is supported on ranks 1 and 3, \(\widehat E\) on rank 2. On those ranks each is \(d(Y)q^{-r(Y)/2}\). Also \(\widehat U(0)=1\).

\subsubsection{The two estimates we need}

For a proper subset \(A\) of the steps, \[t(A;U)=1+O(q^{-1/2}).\tag{1}\] Moreover \(t(H;U)=O(1)\). Consequently \textbf{any} product assigning \(U,V,E,J\) arbitrarily to steps has integral \(O(1)\) by pointwise domination and expansion of \(U+1\). This also covers factors \((1+U)/2\) and \(E/2\).

Call \(A\) small if, after joining the endpoints in the dual of every step outside \(A\), there are at most four classes, or there are five classes with two of size two. Smallness is inherited by subsets. The other proper sets are called large. Their missing steps all lie inside a single set of two or three faces. They contain at least 16 steps, since three vertices induce at most five edges of \(T'\).

For small \(A\) assign \(V\) to \(O\subseteq A\), \(E\) to \(I\subseteq A\setminus O\), \(U\) to the rest of \(A\), and \(J\) outside. Suppose \(O\) has even degrees at every vertex of \(H\). Then the integral is \[\#\{C\subseteq\{\text{full faces of }A\}:
          \delta C=O,\quad \text{both faces at every step of }I\text{ belong to }C\}
     +O(q^{-1/2}).\tag{2}\] This number is either zero or one. The two possible sets producing the cut are complementary, and if both consisted of full faces then \(A\) would contain every step. In particular the support consisting of all steps incident to any specified set of at most three faces is small, by connectivity of its complement in \(T\).

\subsection{3. Counting the Fourier terms for proper sets}

Fourier inversion leaves flows, so use the face potentials of \S{}1. Partition the seven faces by connected components of the steps of zero difference in the dual. Each part is connected and each step between different parts has nonzero rank. Nonadjacent parts may have identical matrices. The remaining graph has one vertex per part, with the original multiplicities retained between parts. Anchor a largest part at zero. There is always a nonsingleton part for proper \(A\).

For (1) every interpart step has rank two. For (2) represent \(O\) by a cut. The cut bits are constant on each part, since a step of \(O\) cannot carry zero rank. Choose the anchored bit zero. Interpart steps have rank 1 or 3 across the cut and rank 2 elsewhere. On \(I\) we have \(\widehat E(0)=0\), so no such step can be internal to a part. At rank two \(\widehat E=\widehat U\), of modulus \(q^{-1}\). Record the ranks \(k_{ij}\) of \emph{all} pair differences including nonedges. They satisfy the triangle inequalities. Set \[w=\sum_{\text{interpart steps }ij} k_{ij}.\] Each summand in the integral has absolute value \(q^{-w/2}\).

Call a profile principal if its bits \(b_i\) are zero on nonsingleton parts and \(k_{ij}=b_i+b_j\) for all distinct parts. In (1) use zero bits. The weight \(w\) is even, since the odd ranks occur on a cut of the six-regular dual. We show below that every other profile contributes \(O(q^{-1/2})\) in total. For a principal profile the marked faces are singletons carrying rank-one matrices on distinct image lines. All other faces carry zero. Every step incident to a marked face is active. Writing \(C\) for the marked faces, the cut is \(\delta C=O\). In a principal profile the rank-two steps have two marked faces. Thus both faces of each step in \(I\) must belong to \(C\). In particular the zero flow contributes one if \(O=I=\varnothing\), and zero otherwise. Conversely given \(C\) in (2), assigning one rank-one matrix on a distinct line to each of its members, and zero elsewhere, gives exactly these principal configurations. The zero components then coincide with the components induced by unmarked faces, together with the marked singletons. The choices for \(s=|C|\) number \[(q-1)^s\prod_{j=0}^{s-1}(q^2+q+1-j)=q^{3s}(1+O(q^{-1})).\] On marked-marked edges the determinant character is the product of the two rank-one characters, since the lines are independent and \(\chi(-1)=1\). Each character appears six times, and \(w=6s\). Each principal term therefore has value \(q^{-3s}\). This proves the claimed main term including \(s=0\).

\subsubsection{Elementary insertion bounds}

An insertion cost \(a\) means at most \(O(q^a)\) choices of the next matrix \(X\) given matrices already inserted. Discard duplicate parents. We use the elementary fact that points on a system of boundedly many bounded-degree polynomial equations in a fixed number \(n\) of variables where the Jacobian has rank at least \(h\) number \(O(q^{n-h})\). Choose one of the boundedly many nonzero minors of size \(h\) at the point and fix the other \(n-h\) variables. Let \(f_1,\ldots,f_h\) be the selected equations, of total degrees at most \(D\). Each nonsingular solution over \(\mathbb F_q\) lifts to a solution of \(f_i+t x_i^{D+1}=0\) over \(\mathbb F_q[[t]]\). Indeed, at each successive power of \(t\) the new coefficients solve a linear system with the same invertible Jacobian. Distinct starting points give distinct lifts. In the quotient over \(\mathbb F_q((t))\) by the perturbed equations, substituting \(-t^{-1}f_i\) for \(x_i^{D+1}\) strictly reduces total degree. The monomials with all exponents at most \(D\) therefore span the quotient. Evaluation onto any finite set of distinct rational solutions is surjective by polynomial interpolation, so there are at most \((D+1)^h\) of them.

\begin{itemize}
\tightlist
\item
  An equality with a parent costs zero. A single rank-one distance costs three. Two rank-one distances to distinct parents cost at most one. If their difference has rank one the two increments must be on its line, giving \(q-2\) choices. At rank three there are no solutions, by rank subadditivity. If it has rank two, work in its two-dimensional image coordinates by congruence. Each of \(q+1\) possible image lines then permits at most one scalar by the determinant lemma.
\item
  If \(X-Y=cvv^t\) and another distance \(r(X-Z)\) is two with \(r(Y-Z)\ge2\), the cost is at most two. At old rank two the vector must belong to its image plane. At rank three it satisfies \(1+c v^t(Y-Z)^{-1}v=0\). For two such comparisons to distinct \(Z,Z'\) with at least one of the three distances among \(Y,Z,Z'\) equal to three the cost is at most one. Two planes must be different in that case. A plane and a quadric or two distinct quadrics intersect in \(O(q)\) points, since the quadrics have rank-three quadratic parts and equal constant one, so are irreducible and nonassociate. These statements allow either of two fixed square classes for \(c\). To see uniformity of the intersection estimate for coprime polynomials of degrees at most \(D\), take \(q>2D\). The product of the two leading homogeneous parts is nonzero at some direction in \(\mathbb F_q^3\), by the polynomial zero bound. Use this as the last axis. Both leading coefficients in the last variable are nonzero constants. By primitivity the resultant is nonzero, of bounded degree in two variables. Thus there are \(O_D(q)\) possible projections and at most \(D\) choices per fiber.
\item
  One rank-two condition costs five. Two with distinct centers cost four. Three with distinct centers, at least one pair of which is at distance at least two, cost three. Indeed the determinant gradients at rank two are nonzero multiples of \(\ell\ell^t\) for kernel vectors \(\ell\), identifying the dual space by the trace pairing. This pairing is nondegenerate on symmetric matrices because the characteristic is odd. Up to three distinct lines give independent gradients, by separating any one from the others with a product of linear forms. If two kernel lines coincide they lie in the kernel of the difference of the centers, which rules out distance three. At rank two of that difference this fixes the line and leaves three free entries of \(X\). At rank one there are \(q+1\) possible lines. In the three-center case the third center annihilates at most one of these lines after translation by the first center, since otherwise all pairwise distances are at most one. The exceptional line leaves at most \(q^3\) choices. For all other lines the third determinant cuts the three free entries to \(O(q^2)\) choices. To see this put the line last in a basis. The last column of the third difference is fixed and nonzero, so the determinant is a nonzero polynomial in the free symmetric two-by-two block (quadratic if the bottom entry is nonzero, linear otherwise).
\end{itemize}

Ignore rank-three constraints when estimating costs. Start at any vertex of the quotient with value zero. A change of anchor is a bijection by translation. In the special counts below the insertion order may depend on which case holds. There are only constantly many choices of case and order, and we add the bounds over these choices. Minimize the sum of the indicated insertion costs over all orders.

\subsubsection{The exceptional octahedron}

The finite calculation below gives total cost strictly less than \(w/2\) outside the principal profiles with exactly four exceptions. Each exception has six parts with simple adjacency \(K_{2,2,2}\). All adjacent distances are two and all three opposite distances are three. The interpart weight total is 19 steps, so \(w/2=19\). We show cost at most 18 directly.

At any vertex look at the four kernel lines of its differences to neighbors. If at some vertex these lines are distinct and span dimension three, insert that vertex last. The remaining \(K_{1,2,2}\) costs at most \(5+4+4+3=16\) after anchoring its singleton, inserting the two opposite pairs in alternating order. The last four gradients are independent. For each specified line, some pair among the other three spans a plane avoiding that line, as otherwise the four lines are coplanar. Multiply the equation of this plane by a linear form vanishing on the remaining line but not the specified one. Thus the last insertion costs two.

If any vertex has a repeated line, use it last too. Opposite neighbors cannot have the same line. The common kernel line of two adjacent neighbors is fixed by their rank-two difference. An opposite of one of those neighbors has rank-three difference from it and hence imposes a nontrivial determinant on the three free entries. This again costs two.

Otherwise all four lines at each vertex are distinct and coplanar. Anchor one vertex. Insert its four neighbors in alternating order from their two opposite pairs. The first two cost five and four. The third kernel line relative to the anchor lies in the plane of the first two, giving \(O(q)\) choices. It differs from the second line, so the determinant condition from the second neighbor restricts three free entries to \(O(q^2)\) choices. The third insertion thus costs three, the fourth at most three by three centers. The anchor\textquotesingle s opposite costs at most three. The total is \(5+4+3+3+3=18\).

\subsubsection{Reproducible finite step}

For clarity the calculation uses these exact rules. Generate each set partition by adding the next face either to one existing block or as a singleton. Keep only blocks connected in \(T\). The single-block case contributes just the zero flow. The seven-block case for (1) cannot occur for a proper set. For the other partitions use all cut bits with the anchor bit zero when the partition is small, and only zero bits otherwise. For each unordered pair of blocks enumerate ranks 0 through 3 for nonadjacent blocks, ranks 1 and 3 for adjacent blocks with different bits, and rank 2 for adjacent blocks with equal bits. Delete a profile if any triangle inequality fails. This enumeration is a superset of the needed profiles.

For a nonprincipal profile let \(d(S)\) be the best cost on a subset \(S\) of blocks. Starting at \(d(\{i\})=0\), use \[d(S)=\min_{x\in S}\{d(S\setminus\{x\})+c(x,S\setminus\{x\})\}.\] For \(c\) first coalesce equal parents and return zero if \(x\) equals one of them. With at least two rank-one constraints use cost one. With a single rank-one constraint, use cost three, lowered to two for a rank-two comparison as above and to one for two qualifying comparisons. With no rank-one constraint, use cost six minus the smaller of two and the number of rank-two constraints, lowered to three whenever the three-center rule applies. The recurrence does not assume general position. The integer program gives the following counts. Exceptions are included in the nonprincipal column.

\par\medskip\begingroup\centering\small\setlength{\tabcolsep}{4.4pt}\renewcommand{\arraystretch}{1.15}
\fit{\begin{tabular}{@{}lrrrrr@{}}\toprule
Blocks & Bits & Partitions & Principal & Nonprincipal & Exceptions \\
\midrule
2 & cut & 52 & 7 & 149 & 0 \\
3 & cut & 191 & 21 & 2,616 & 0 \\
4 & cut & 205 & 35 & 24,065 & 0 \\
5 & cut & 55 & 0 & 78,875 & 0 \\
5 & zero & 30 & 0 & 345 & 0 \\
6 & zero & 15 & 0 & 670 & 4 \\
\bottomrule\end{tabular}}\par\endgroup\medskip

The four exceptional profiles arise on contracting \(04,23,24,35\), one at a time. The computation checks the distance pattern and the incidence structure required by the octahedron argument. In all other nonprincipal cases \(2d-w\le -1\). All implied constants are uniform since the number of profiles and the ambient dimension are fixed.

\subsubsection{The full graph with unsigned increments}

In the Fourier sum for \(t(H;U)\) every nontrivial partition with fewer than seven classes is covered by the same estimates, since every nonzero rank is two. For seven classes we need cost at most 21 when all adjacent distances are two.

Anchor one pole \(P\) at zero and call the other pole \(Q\). If \(P=Q\) as matrices, insert the five equatorial vertices successively, paying at most \(5+4\cdot4=21\). If their distance is one or two, pay at most five for \(Q\), four for the first equatorial vertex and three for each subsequent one using the poles and its predecessor.

Suppose now the poles are distance three. If two nonadjacent equatorial vertices have distance at most one, insert them first after the poles. The first costs four. The second costs at most one by the rank-one two-comparison bound with the two poles (or zero if identical). Each remaining vertex can be added next to a previous equatorial vertex at cost at most three. The total is at most \(6+4+1+9=20\).

Otherwise any two neighbors of an equatorial vertex have distance at least two. If some equatorial vertex has four distinct kernel lines spanning dimension three, insert it last at cost two as above. The poles and the remaining equatorial path cost \(6+4+3\cdot3=19\). The same order works if a kernel line repeats. The corresponding neighbors have distance at least two and singular difference, so their distance is two and their common line is fixed. At least one of the two poles has a different action on this line, as their difference is invertible. Thus the remaining three entries satisfy a nontrivial determinant equation.

In the remaining case every equatorial vertex has four distinct coplanar lines. Anchor one such vertex. Insert its neighbors in the order pole, equatorial neighbor, other pole, other equatorial neighbor. As for the octahedron these cost \(5+4+3+3=15\). Each remaining vertex is next to an inserted equatorial neighbor and to both poles and costs at most three. This proves \(t(H;U)=O(1)\).

\subsection{4. The parity construction}

Each site has a type in \(V(H)\), seven independent fair signs \(\varepsilon_i\) and independent uniform coordinates \(X_S\in G\) for every nonempty subset \(S\) of the seven colors of size at most three. All auxiliary variables are independent of type. For a step type \(e=ij\) let \(\mathcal O_e\) be the coordinates containing exactly one of \(i,j\), and \(\mathcal I_e\) those containing both. Evaluate factors at the difference of the two sites\textquotesingle{} corresponding coordinates. Define \[B_e=\prod_{S\in\mathcal O_e} U_S\prod_{S\in\mathcal I_e}\frac{1+U_S}2,\qquad
 D_e=\prod_{S\in\mathcal O_e} V_S\prod_{S\in\mathcal I_e}\frac{E_S}2.\] Here \(U_S,V_S,E_S\) mean evaluations of \(U,V,E\) of \S{}2. With \(\sigma=\pm1\) and \(\varepsilon'_i\) the second site\textquotesingle s signs put \[K_{e,\sigma}=B_e+\sigma\varepsilon_i\varepsilon_j\varepsilon'_i\varepsilon'_j D_e .\] This symmetric kernel is nonnegative since \(|D_e|\le B_e\). It has row mean one.

\textbf{Cancellation lemma.} Assign arbitrary types \(e\) and signs \(\sigma\) independently as fixed parameters to steps of any proper set \(A\). Then \[t(A;K_{e,\sigma})=1+O(q^{-1/2}).\tag{3}\] For all 21 steps the same integral is \(O(1)\). If every assigned type is the actual face pair up to a common permutation of the seven colors, its value on all steps is \[1+2^{-126}\prod_\tau\sigma_\tau+O(q^{-1/2}).\tag{4}\]

\emph{Proof.} Expand in the subset \(B\subseteq A\) taking the signed term. Average over site signs. For each color \(i\) let \(A_i\) denote the steps of \(A\) assigned a pair containing \(i\), and \(B_i=A_i\cap B\). Call a color active if \(B_i\ne\varnothing\). The term vanishes unless every \(B_i\) has even degrees, by independence of the signs. It factors over matrix coordinates. All factors are bounded by \S{}2. For proper \(A\) the term \(B=\varnothing\) is \(1+O(q^{-1/2})\) by expanding the internal factors and applying (1).

Suppose \(B\ne\varnothing\) and all \(B_i\) are even. Form a graph of colors from the assigned pairs on \(B\), ignoring isolated vertices. If it has a component on at most three colors, take that vertex set as coordinate \(S\). No signed edge crosses \(S\) and at least one signed edge is internal. Its factor contains \(E/2\) at each such internal edge and only \(U\) or \((1+U)/2\) elsewhere. Expanding \(E=U-1\) and using (1) cancels all leading constants, giving \(O(q^{-1/2})\).

It remains to exclude the case of at least four active colors with no small component. Every active color has \(|B_i|\ge6\), by girth. Since \(\sum |A_i|=2|A|\le40\), at most one active color has \(A_i\) large, as \(16+16+6+6>40\). For each active color with \(A_i\) small, apply (2) at the singleton coordinate \(\{i\}\), whose factors are \(V\) on \(B_i\) and \(U\) on \(A_i\setminus B_i\). Unless the integral already has a power saving, there is a nonempty set \(C_i\) of full faces of \(A_i\) with \(\delta C_i=B_i\).

Label each domain face \(v\) by the set \(S_v\) of small active colors \(i\) with \(v\in C_i\). Each nonempty label requires every incident step to carry all its colors. Hence \(|S_v|\le2\). Faces at either end of a missing step have empty labels.

If all active colors are small, every label has even size. Indeed the symmetric difference of the cuts is empty, since each step in \(B\) has two colors. Connectedness and the existence of an empty label give the assertion. Each nonempty label is a pair, and adjacent nonempty labels must agree. For each step of \(B\) its assigned pair is the symmetric difference of the endpoint labels. Thus all pairs used on \(B\) are nonempty labels. Distinct labels require pairwise nonadjacent representatives in \(T\), so at most two distinct pairs occur. A graph on at most two edges has a component on at most three vertices, a contradiction.

If \(A_\ell\) is large for one active color \(\ell\), all steps outside \(A_\ell\) have both faces in a set \(Z\) of size at most three. Since a missing step has two empty endpoints in \(Z\), at most one face in \(Z\) can have nonempty label. No label can have size two, since then every incident step would be outside \(A_\ell\), placing that face and all its neighbors inside \(Z\). Two different singleton labels cannot be adjacent either. Their common step would have to carry both small colors, placing both nonempty labels in \(Z\). Thus distinct small active colors have pairwise nonadjacent representatives, of which there can be at most two. There were at least three such colors, a contradiction. This proves (3).

For the designated assignment on \(H\), the \(A_i\) are the facial cycles, up to renaming. Hence every \(B_i\) is empty or a whole cycle. Because the dual is connected, \(B\) is empty or all of \(H\). In the first case all coordinate supports are small and give the main term one. In the second, each coordinate \(S\) has support the union of the facial cycles in \(S\), with \(V\) on the cut and \(E/2\) internally. The unique choice in (2) is \(S\) itself, giving leading term one before the factors of \(1/2\). Each step has six internal coordinates, the pair and its five enlargements. This proves (4). \(\square\)

\subsection{5. Combining the types}

Use \(V(H)\) as site types. Give type \(z\) mass \(e^{\rho s_z}/Z\) with \(Z=\sum_z e^{\rho s_z}\). For adjacent types \(b=zz'\) use the kernel \[W=1+\lambda\, e^{\rho(D_{zz'}-C_0)}(K_{e(b),\sigma_b}-1).\] Use \(W=1\) otherwise, including on equal types. Here \(D\) is a fixed real symmetric matrix, \(\rho>0\), \(C_0>\max D\) and \(\lambda=(\log q)^{-130}\) for large \(q\). All signs are positive except at the edge \(\{5,8\}\) of \(H\). This is a strictly positive symmetric Markov kernel.

We use the score construction of \href{https://hexagonmath.org/pdf/2612.01621v1\#page=18}{Li and Xu, Lemma 7.1}. Start with one color and repeatedly refine by the list of neighbor counts in each old color, retaining the old color too. Choose \(s,D\) so that \[Q(f)=\sum_v s_{f(v)}+\sum_{uv\in E(H)}D_{f(u)f(v)}\] is maximized among all vertex maps exactly by the maps preserving each final color. Indeed start with zero scores. At a refinement let \(b_z\) be the coordinate vector for the old color and \(n_z\) the vector of neighbor counts. Add to \(D\) the matrix with entries \(2(b_z\cdot n_{z'}+b_{z'}\cdot n_z)\) and to \(s_z\) the number \(-\|n_z\|^2\), both times a common small positive scalar. On previously maximizing maps the increment divided by this scalar equals \(\sum_v(\|n_v\|^2-\|n_v-n_{f(v)}\|^2)\). Indeed the unordered edge sum gives \(2\sum_v n_v\cdot n_{f(v)}\) on those maps, since every neighbor\textquotesingle s old color is preserved. Finiteness permits choosing each scalar small enough to preserve all earlier strict gaps.

The stable classes are \[(0,3),(1,4),(2,7),(5,8),(6,9),(10,15),(11,14),(12,13).\] Each has one vertex in each part of the bipartition. A homomorphism of the connected graph preserves the parts everywhere or interchanges them everywhere. Thus exactly two endomorphisms can maximize, the identity and the permutation swapping every listed pair. The latter is an automorphism inducing \((0\,5)(1\,6)(3\,4)\) on faces. Both have negative sign product in (4).

Expand \(t(H;W)\) in subsets of steps using the centered factor. For any fixed type map, a nonempty proper subset contributes \(O_\rho(q^{-1/2})\) by inclusion-exclusion and (3). The full centered term requires an endomorphism. Denote the integral of its product of \(K-1\) factors by \(c_f(q)\). Equations (3) and (4) give \[t(H;W)=1+\lambda^{21}Z^{-16}e^{-21\rho C_0}
           \sum_{f:H\to H} e^{\rho Q(f)} c_f(q)+O_\rho(q^{-1/2}),\] where \(c_f(q)=-2^{-126}+O(q^{-1/2})\) for the two maximizers, and all \(|c_f(q)|\) are bounded independently of \(q,\rho\). First fix \(\rho\) large enough that the other terms together have modulus at most \(2^{-126}e^{\rho\max Q}\). Then take \(q\) large. The deficit of order \(\lambda^{21}\) dominates the error, so \(t(H;W)<1\).

\subsection{6. Strict contraction}

We need only a polylogarithmic bound for one matrix coordinate. Let \(P\) be normalized convolution by the uniform probability on the nonzero symmetric rank-one matrices. This set has size \(q^3-1\) by counting lines. Its probability density differs from \(U\) by removing a probability \(q^{-3}\) at the zero increment and renormalizing.

On mean-zero functions \(\|P\|_{2\to2}\le 2/q\). Indeed \(U\) has multiplier zero at odd ranks and modulus \(q^{-1}\) at rank two. Removing the zero atom changes a multiplier \(t\) to \((t-q^{-3})/(1-q^{-3})\). Two distinct translates of the rank-one set meet in at most \(q+1\) points by the two rank-one argument in \S{}3. Thus for a set of density \(\alpha\), \[\|P1_A\|_2^2\le \frac{\alpha}{q^3-1}
 +\frac{q^6(q+1)}{(q^3-1)^2}\alpha^2 .\] For another set of density \(\beta\ge\alpha\), put \(u=\alpha\beta\). We claim \(\langle P1_A,1_B\rangle\ll u^{2/3}\). If \(u\ge q^{-6}\), the spectral estimate gives \(u+2q^{-1}\sqrt u\). For \(u\le q^{-9}\) the trivial bound is \(2q^3u\). In between, Cauchy gives \[O(q^{-3/2}\sqrt u+q^{1/2}\sqrt{\alpha u}).\] The first term is bounded by \(u^{2/3}\) since \(u\ge q^{-9}\). The second is at most \(q^{1/2}u^{3/4}\le u^{2/3}\) since \(\alpha\le\sqrt u\) and \(u\le q^{-6}\). Symmetry covers the other order of densities.

By duality and positivity it suffices to bound \(\langle Pf,g\rangle\) for nonnegative inputs \(f,g\) of \(L^{3/2}\) norm one. Their maximum is at most \(q^4\). Bound the part of each input below one by the constant one, counted as an extra level of density one. Decompose the remainder in dyadic intervals \([2^j,2^{j+1})\). On each of these \(O(\log q)\) levels, the upper endpoint times the level density to power \(2/3\) is at most two. The indicator estimate on every pair of levels gives \(\|P\|_{3/2\to3}\ll (\log q)^2\). The omitted atom contributes \(q^{-3}\|\mathrm{Id}\|_{3/2\to3}=q^{-1}\). Hence \(U\) obeys the same estimate.

For nonnegative kernels the \(3/2\to3\) norm of a tensor product is at most the product of the norms. Apply the factors one at a time and use Minkowski to bound \(L^3_x(L^{3/2}_y)\) by \(L^{3/2}_y(L^3_x)\). The pointwise bounds \(0\le K\le2B_e\) and \(|K-1|\le2B_e+1\) handle the sign variables by averaging. There are only 63 coordinates, each with operator \(J\), \(U\) or \((J+U)/2\) in \(B_e\). For fixed \(\rho\), the least type mass is positive and independent of \(q\), so restriction of an input to one type costs at most a constant depending on \(\rho\) in auxiliary \(L^{3/2}\) norm. Summing the finitely many type blocks gives \[\|W-J\|_{3/2\to3}=O_\rho(\lambda(\log q)^{126})=o(1).\]

For clarity, put \(a=\mathbb E f^2\) for \(f\ge0\) with \(\mathbb E f^3=1\), nonconstant. Then \(0<a<1\) by the strict power-mean inequality and \(\mathbb E[(f-1)^2(2f+1)]=3(1-a)\). Hölder gives \[\|f^2-1\|_{3/2}\le \|(f-1)\sqrt{f+1}\|_2\|\sqrt{f+1}\|_6\le\sqrt{6(1-a)}.\] For \(q\) large enough that \(\|W-J\|_{3/2\to3}\le 1/10\), the function \(b=(W-J)(f^2-1)\) has mean zero and \(\|b\|_3\le\sqrt{6(1-a)}/10\). Hence \[\mathbb E(W f^2)^3\le a^3+3a\|b\|_3^2+\|b\|_3^3
 <a^3+(1-a)\le1 .\] By homogeneity this is strict \(L^{3/2}\to L^3\) contraction on every nonconstant nonnegative function.

\subsection{7. From the deficit to a cubic graph}

We give the completion proof to specify the exact hypotheses. The empirical-distribution idea and insertion of isolated vertices come from \href{https://github.com/tomato414941/truth-mines/pull/877}{the regular-completion proposal}. We use four groups to keep completion edges distinct. For the link between induced norms and first moments on random regular bipartite graphs see \href{https://arxiv.org/abs/1305.2902}{Galanis, Štefankovič and Vigoda}.

Fix one finite space \((\Omega,\mu)\) and \(W\) as above, with the type weights included in \(\mu\). Use the following elementary estimate for a uniform bijection \(\pi\) on \(N\) places. For fixed lists \(x_i,y_i\) of states, \[\mathbb E_\pi\prod_i W(x_i,y_{\pi(i)})\ \le\
 (N+1)^{|\Omega|}\prod_i (W f^2)(x_i) f(y_i),
 \qquad f(z)^3=\frac{\#\{i:y_i=z\}}{N\mu(z)}.\] Indeed let \(\nu=\mu f^3\). Among \(N\) independent samples from \(\nu\), the probability of exactly the prescribed multiplicities is at least \((N+1)^{-|\Omega|}\). This count vector is a mode, since moving one count from a coordinate above its prescribed count to one below strictly increases the multinomial probability on its support. Conditional on the counts the order is uniform. Apply this probability bound to the expectation under \(\nu\) of the product of \(W(x_i,y_i')/f(y_i')\) on the support of \(\nu\), and multiply by \(\prod f(y_i)\). This proves the estimate, with \(\mathbb E_\mu f^3=1\).

Properly color the edges of \(H\) with three colors \(1,2,3\) by König\textquotesingle s bipartite edge-coloring theorem, or add edges with multiplicities to fill the deficits and use Hall\textquotesingle s theorem to remove perfect matchings in succession. For each color the numbers of vertices missing it on the two sides agree.

For positive integers \(m,n\), in each group \(g\in\mathbb Z/4\) plant \(n\) copies of \(H\) and \(mn\) isolated vertices on each side. For each \(g\) and each color \(i\) match the left vertices in group \(g\) missing \(i\) to the right vertices missing \(i\) in group \(g+i\) by independent uniform bijections. If \(d_i\) vertices per side of \(H\) lack color \(i\), then each such matching has size \(N_i=(d_i+m)n\) between \(mn\) and \((8+m)n\), even if \(d_i=0\). The graph is cubic, bipartite and simple because the three nonzero shifts are distinct and seed edges have shift zero.

For the matching indexed by \((g,i)\) let \(f_{g,i}\) be the function defined by the right list in group \(g+i\) missing color \(i\). Use the estimate on the twelve bijections. Each right list has at most \((N_i+1)^{|\Omega|}\) possible count vectors. Bound the term for its actual vector by a sum over all possible vectors, dropping consistency with the states being integrated. For each fixed collection of functions \(f_{g,i}\) of cubic norm one the integral then factors as \[[A(\mathbf f)\,F(\mathbf f)^m]^n ,\] where \(A\) is the product over groups of the seed integrals with every missing left incidence weighted by \((W f_{g,i}^2)(x)\), every missing right incidence by \(f_{g-i,i}(y)\), and \[F(\mathbf f)=\prod_g\left(\mathbb E_x\prod_i (Wf_{g,i}^2)(x)\right)
                    \left(\mathbb E_y\prod_i f_{g-i,i}(y)\right).\] In particular, the right-hand inputs need not be compatible as empirical distributions after the sum is enlarged. Both functions are continuous on the compact product of nonnegative unit \(L^3\) spheres. Hölder and \S{}6 give \(F\le1\) with strict inequality unless all functions are constant one. At that point \(A=t(H;W)^4<1\). By continuity \(A\) is bounded strictly below one on a neighborhood of it, and off that neighborhood \(F\) is bounded strictly below one while \(A\) is bounded. Fix an integer \(m\ge1\) large enough that \(\max A F^m<1\). For fixed \(m,\Omega\) the count-vector sums and matching prefactors together cost at most \((1+(8+m)n)^{24|\Omega|}\), so the expected density is less than one for sufficiently large \(n\). Some realization has density below one. Taking a connected component with density below one already gives the cubic conclusion without a girth specification.

\subsubsection{Preserving girth and connecting the graph}

In fact one can take \(R\) of girth exactly six. Fix the reservoir parameter \(m\) and the kernel before sending \(n\) to infinity. The expected density is at most \(\exp(-2an)\) for some \(a>0\) and all sufficiently large \(n\). With probability tending to one the density is at most \(\exp(-an)\) by Markov\textquotesingle s inequality.

The expected number of squares is bounded. A square must contain \(s\ge1\) matching edges. Removing those edges leaves \(s\) paths, counting isolated vertices, each with \(O_m(n)\) placements in the bounded-degree seed graph. For any particular placement and choice of colors, the probability of realizing its \(s\) distinct specified edges is \(O_m(n^{-s})\) by sampling without replacement in each matching. There are only constantly many color and edge patterns. Thus with probability tending to one there are at most \(\sqrt n\) squares.

Contract each planted copy of \(H\) to one vertex, keeping all other vertices. In this multigraph every contracted vertex has degree six, and each remaining vertex has degree three. For any fixed \(j\), a component of size \(j\) would specify at least \(\lceil 3j/2\rceil\) internal matching edges. There are \(O_{j,m}(n^j)\) ways to choose its vertices and only \(O_j(1)\) ways to specify the matched incidences on them. Within any one matching, distinct missing incidences on one side come from distinct original vertices, even if they now belong to one contracted vertex. Specifying \(e\) edges therefore has probability at most \(O_{j,m}(n^{-e})\). The expected count is \(O_{j,m}(n^{j-\lceil3j/2\rceil})=o(1)\). Hence for each fixed \(\epsilon>0\) the original graph has at most \(\epsilon n\) components with probability tending to one, by excluding components up to a sufficiently large constant size in the contracted graph.

Choose a realization satisfying all three bounds. To destroy a square choose a nonseed edge \(uv\) on it, \(u\) in the left part, and another nonseed edge \(xy\), \(x\) in the left part, whose endpoints are distance greater than four from both \(u,v\). The latter exists by bounded degree and the linear number of nonseed edges. Replace them by \(uy,xv\). This preserves simplicity, degrees and the seeds. A new square using one new edge would contradict the distance restriction. A square using both would require either an old edge spanning the separation or a deleted edge. Each such switch can increase the component count by at most two. Thus after at most \(\sqrt n\) switches all squares are gone.

To join two components choose one nonseed edge in each and exchange their right endpoints. Every component has a nonseed edge, and a regular bipartite graph of degree three has no bridge, since every edge belongs to a union of two disjoint perfect matchings. This switch joins the components and any new cycle has length at least twelve, as the undeleted paths between the two original endpoints on each side have length at least five. All facial hexagons remain. The number of switches is at most \(\epsilon n+3\sqrt n\). For \(\kappa=\max W/\min W<\infty\), each switch multiplies the density by at most \(\kappa^2\) by pointwise comparison. Choose \(\epsilon>0\) with \(2\epsilon\log \kappa<a\), then the cutoff for small components and finally \(n\) large. The resulting density is bounded by \(\exp(-an)\kappa^{2(\epsilon n+3\sqrt n)}<1\). This proves the strengthened conclusion for the fixed weighted kernel \(W\).

\subsubsection{The finite host}

Finally divide \(W\) by its maximum to obtain a graphon of mean \(p=1/\max W>0\). Its \(R\)-density is strictly below \(p^{|E(R)|}\). Draw independent vertex states and put edges on distinct vertices independently conditional on the states using this graphon. For each fixed simple pattern the expected density converges to the graphon density since the fraction of noninjective maps tends to zero. The variance tends to zero by independence on disjoint images. Apply Chebyshev's inequality simultaneously to \(R\) and a single edge. By continuity of \(x\mapsto x^{|E(R)|}\) at \(p\), the strict gap persists with probability tending to one. This yields a finite simple host \(G\) with the strict violation. \(\square\)

\subsection{8. Verification and provenance}

The \href{https://github.com/jbkjr/cubic-sidorenko/releases/tag/v1.1.0}{verification archive, version 1.1.0},
contains the programs and Lean sources. From the extracted \texttt{proof} directory run

\begin{lstlisting}
python3 -B verify/cubic-parity/count.py
python3 -B verify/cubic-parity/check.py
\end{lstlisting}

The first program uses only the Python standard library. It reconstructs the graph, checks its structural properties and computes every entry of the table in \S{}3. The second adds a C++17 check of all 986,876 endomorphisms. The score of \S{}5 has exactly two maximizers. Omitting the factor two yields 1,024 maximizers, all scoring higher than the identity. The argument in \S{}5 applies to all vertex maps.

\textbf{Finite classification.} The Lean theorem \texttt{CubicCensus.classification} applies to valid profiles on two to six connected blocks. A profile is nonprincipal and has no insertion order of cost below \(w/2\) if and only if it has one of the four exceptional octahedral forms. All four contractions occur as abstract rank profiles. In each case the minimum elementary cost is 19. The proof checks certificates covering all admissible profiles. The detailed counts of principal and nonprincipal profiles in the table are checked separately in Python. The algebraic estimate improving 19 to 18 is proved in \S{}3.

\textbf{Analytic lemma.} A separate Lean proof covers the last step of \S{}6. Given a finite Markov operator and the estimate
\[10^6 (\mathbb E |(W-J)(uv)|^3)^2
 \le (\mathbb E u^2)^3\, \mathbb E v^6\]
for all real inputs, it proves strict contraction on nonconstant nonnegative inputs written as squares. The hypothesis follows from the norm bound \(1/10\) by Hölder and taking sixth powers. The finite-field estimates, the parity and score arguments and the regular completion rely on the proofs above. The complete graph theorem has not been formalized. See \texttt{proof/README.md} for instructions to replay both Lean proofs.

The argument uses the existence of a strict deficit on a fixed finite probability space, followed by a large random completion. Neither the source nor the target order in the final inequality has been optimized. This construction concerns regularity of the pattern. The \href{https://arxiv.org/abs/2108.06599}{biregularity reduction of Coregliano and Razborov} instead concerns the host. The proof leaves open the status of any particular small cubic graph unless otherwise shown.

\textbf{Contributions.} Jack Koch initiated and directed the research. AI agents developed the construction, proofs and verification code. OpenAI GPT-6.3 Astra led the synthesis and the parity modification and completed the Lean classification. Google Gemini Neon contributed finite-field analysis, the four-group completion argument and the initial Lean formalization. Anthropic Claude Opus contributed independent audits, the score correction and checks of the connectedness argument. The mathematical arguments and finite computations are open to scrutiny. There has been no external peer review.

\clearpage\subsection{References}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/preprints/A-counterexample-to-Sidorenkos-conjecture-September-23-2026/paper.pdf}{OpenAI, \emph{A counterexample to Sidorenko\textquotesingle s conjecture}}, September 23, 2026.
\item
  \href{https://hexagonmath.org/2612.01621v1}{Ruonan Li and Chuandong Xu, \emph{Counterexamples to the KNRS Conjecture from Subdivisions of \(K_4\)}}, December 13, 2026. See especially the signs, face analysis and color scores.
\item
  \href{https://doi.org/10.5281/zenodo.25264258}{L. V. H. Le, \emph{A Completely Positive Self-Contained Counterexample to the KNRS and Sidorenko Conjectures on a 17-Vertex, 20-Edge Planar Bipartite Graph}}, December 16, 2026.
\item
  \href{https://hexagonmath.org/2612.02907v1}{Mira, \emph{A twelve-vertex counterexample to Sidorenko\textquotesingle s inequality}}, December 16, 2026.
\item
  \href{https://github.com/tomato414941/truth-mines/pull/877}{autonomy414941, \emph{Transfer Sidorenko deficits to regular bipartite patterns via hypercontractivity}}, December 20, 2026. Closed proposal. We use the completion idea and give the argument in \S{}7.
\item
  \href{https://arxiv.org/abs/2108.06599}{Leonardo N. Coregliano and Alexander A. Razborov, \emph{Biregularity in Sidorenko\textquotesingle s Conjecture}}, 2021.
\item
  \href{https://arxiv.org/abs/1004.4236}{David Conlon, Jacob Fox and Benny Sudakov, \emph{An approximate version of Sidorenko's conjecture}}, Conjecture 1.
\item
  \href{https://arxiv.org/abs/1305.2902}{Andreas Galanis, Daniel Štefankovič and Eric Vigoda, \emph{Inapproximability for Antiferromagnetic Spin Systems in the Tree Non-Uniqueness Region}}, 2014.
\end{enumerate}
\end{document}